\documentclass[11pt, a4paper]{article}
\usepackage[a4paper, margin=2.5cm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{hyperref}
\hypersetup{colorlinks=true, linkcolor=blue, citecolor=blue, urlcolor=blue}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\newtheorem{example}[theorem]{Example}

\newcommand{\T}{\mathbb{T}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\m}{\mathbf{m}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\pr}{\operatorname{pr}}

\title{A note on Proposition 6.2 of\\ ``Hausdorff dimension of thin higher-dimensional solenoidal attractors''}
\author{Ivan Pavlov\thanks{ORCID: \url{https://orcid.org/0009-0007-8035-9871}}}
\date{\today}

\begin{document}

\maketitle

\begin{abstract}
We show that Proposition~6.2 of R.~Bortolotti and E.~F.~da Silva, \emph{Hausdorff dimension of thin higher-dimensional solenoidal attractors}, Nonlinearity \textbf{35} (2022), 3261--3282, is false as stated. The proposition asserts that the product of two intrinsically transversal solenoidal attractors is intrinsically transversal. The proof controls only one of the two blocks in a block-diagonal smallest-singular-value estimate; the second block may vanish. We give a counterexample built from the standard Smale--Williams solenoid and prove the correct statement: when the fibers are non-trivial, the product is intrinsically transversal precisely when the transversality condition is vacuous for both factors, i.e.\ when distinct components have disjoint $\rho$-projections.
\end{abstract}

\section{Introduction}

We recall the setting of \cite{BdS22}. For $i=1,2$, let $E_i\subset\R^{p_i}$ and $F_i\subset\R^{d_i}$ be open, bounded and convex, and let $T_i:\T^{l_i}\times E_i\times F_i\to\T^{l_i}\times E_i\times F_i$ be a $C^r$ map, $r\ge2$, of the form
\begin{equation}\label{eq:class}
T_i(x_i,y_i,z_i)=\bigl(\varphi_i(x_i),\ \nu_i(x_i,y_i),\ \psi_i(x_i,y_i,z_i)\bigr),
\end{equation}
where $\varphi_i$ is an expanding map of degree $N_i\ge2$, $\nu_i$ and $\psi_i$ are contractions with
\[
0<\|D_{z_i}\psi_i(x_i,y_i,z_i)|_{Z_i}\|<\|D_{y_i}\nu_i(x_i,y_i)|_{Y_i}\|<1,
\]
and $D_{y_i}\nu_i(x_i,y_i)|_{Y_i}$ is conformal. Here $Y_i=\{0\}\times\R^{p_i}$ and $Z_i=\{0\}\times\{0\}\times\R^{d_i}$ in the tangent space, as in \cite[\S1.1]{BdS22}. The attractor is
\[
\Delta_i=\bigcap_{n\ge0}\overline{T_i^n(V_i)},\qquad V_i=\T^{l_i}\times E_i\times F_i,
\]
and the stable slice in $x_i$ is $\Delta_i(x_i)=\Delta_i\cap(\{x_i\}\times E_i\times F_i)$. We write
\[
\pi_i(x_i,y_i,z_i)=x_i,\qquad \rho_i(x_i,y_i,z_i)=(x_i,y_i),
\]
and for the product $V_1\times V_2$ we write $\pi(x_1,x_2,y_1,y_2,z_1,z_2)=(x_1,x_2)$ and $\rho(x_1,x_2,y_1,y_2,z_1,z_2)=(x_1,x_2,y_1,y_2)$. Throughout, $\pr_i$ denotes the projection onto the $i$-th factor of a product (on the base $\T^{l_1}\times\T^{l_2}$, on $V_1\times V_2$, or on $(\T^{l_1}\times E_1)\times(\T^{l_2}\times E_2)$).

For a ball $B_i\subset\T^{l_i}$ of radius $<1/2$, the components of $\Delta_i\cap\pi_i^{-1}(B_i)$ are graphs of $S_i(\cdot,\underline a_i)|_{B_i}$ over $B_i$, with $\underline a_i\in I^\infty(x_i)$; this is \cite[Remark~2.1]{BdS22}. We shall use this description throughout.

\begin{definition}\label{def:IT}
$T_i$ is \emph{intrinsically transversal}, written $T_i\in\mathcal T^\times$, if for every ball $B_i\subset\T^{l_i}$ of radius $<1/2$ and every two distinct components $C,C'$ of $\Delta_i\cap\pi_i^{-1}(B_i)$, the submanifolds $\rho_i(C)$ and $\rho_i(C')$ are transversal at every point of $\rho_i(C)\cap\rho_i(C')$.
\end{definition}

Following \cite[Remark~4.1]{BdS22}, we also write $\rho_i(y_i,z_i)=y_i$ for the $y_i$-coordinate projection when applied to $S_i$ and $DS_i$. In the coding formulation (used in the proof of \cite[Proposition~6.2]{BdS22}), the condition reads as follows: for every $x_i$ and every $\underline a_i\ne\underline b_i\in I^\infty(x_i)$ with $\rho_iS_i(x_i,\underline a_i)=\rho_iS_i(x_i,\underline b_i)$,
\begin{equation}\label{eq:ITcoding}
\m\bigl(\rho_iDS_i(x_i,\underline a_i)-\rho_iDS_i(x_i,\underline b_i)\bigr)>0,
\end{equation}
where $\m$ is the smallest singular value of \cite[Definition~2]{BdS22}. The geometric Definition~\ref{def:IT} and the coding formulation~\eqref{eq:ITcoding} coincide except when distinct words parametrize the same component, a distinction that is immaterial for the results below.

We now state the result under discussion.

\begin{proposition}[{\cite[Proposition~6.2]{BdS22}}]\label{prop:original}
Let $T_1,T_2$ be as in \eqref{eq:class} and suppose that $\Delta_1$ and $\Delta_2$ are intrinsically transversal. Then the attractor $\Delta_1\times\Delta_2$ of the product dynamics
\begin{equation}\label{eq:product}
\begin{aligned}
T(x_1,x_2,y_1,y_2,z_1,z_2)=\bigl(&\varphi_1(x_1),\varphi_2(x_2),\nu_1(x_1,y_1),\nu_2(x_2,y_2),\\
&\psi_1(x_1,y_1,z_1),\psi_2(x_2,y_2,z_2)\bigr)
\end{aligned}
\end{equation}
is intrinsically transversal.
\end{proposition}

The purpose of this note is to show that Proposition~\ref{prop:original} is false as stated, to identify the error in its proof, and to give the correct statement. The corrected statement is Theorem~\ref{thm:correct}: when $p_1,p_2\ge1$ (which is automatic in the setting above), the product is intrinsically transversal if and only if both factors have pairwise disjoint $\rho_i$-projections of distinct components, i.e.\ the intrinsic transversality condition is vacuous for each factor. In particular, the class $\mathcal T^\times$ is not closed under products except in this degenerate case.

\section{The error in the proof of Proposition~6.2}\label{sec:error}

Let $\underline a=(\underline a_1,\underline a_2)$ and $\underline b=(\underline b_1,\underline b_2)$ be product words. Since the dynamics \eqref{eq:product} decouples,
\begin{equation}\label{eq:block}
\rho DS(x,\underline a)-\rho DS(x,\underline b)
=\diag(A_1,A_2),\qquad
A_i=\rho_iDS_i(x_i,\underline a_i)-\rho_iDS_i(x_i,\underline b_i).
\end{equation}
For a block-diagonal matrix with blocks $A_i:\R^{l_i}\to\R^{p_i}$ one has
\begin{equation}\label{eq:min}
\m(\diag(A_1,A_2))=\min\{\m(A_1),\m(A_2)\},
\end{equation}
with the convention $\m(A_i)=0$ if $l_i<p_i$.

The proof of \cite[Proposition~6.2]{BdS22} (which omits $\rho$ from its notation, writing $S$ and $DS$) proceeds as follows. Suppose that $[\underline a_1,\underline a_2]_1\ne[\underline b_1,\underline b_2]_1$ and that the $\rho S$-values coincide. Then at least one factor has $[\underline a_i]_1\ne[\underline b_i]_1$; for that factor, \cite[Corollary~4.4]{BdS22} gives $\m(A_i)\ge c_0$. Hence
\begin{equation}\label{eq:somei}
\m(A_i)\ge c_0\quad\text{for some }i\in\{1,2\}.
\end{equation}
The proof then invokes \eqref{eq:min} and concludes $\m(\diag(A_1,A_2))\ge c_0$. This inference is invalid: \eqref{eq:min} is a minimum over \emph{both} blocks, and~\eqref{eq:somei} does not prevent the other block from being zero.

Concretely, take $\underline a_1=\underline b_1$ and $\underline a_2\ne\underline b_2$. Then $A_1=0$ identically, so
\[
\m(\diag(0,A_2))=0
\]
regardless of the size of $\m(A_2)$. The product words still differ, and the product $\rho$-values can coincide at points where the second factor's $\rho_2$-values coincide. Thus the displayed conclusion of the proof fails in the very situation the proposition is meant to cover.

\section{The correct statement}\label{sec:correct}

\begin{definition}[Separated projections]\label{def:separated}
For $i=1,2$, we say that $T_i$ has \emph{separated $\rho_i$-projections} if for every ball $B_i\subset\T^{l_i}$ of radius $<1/2$ and every two distinct components $C,C'$ of $\Delta_i\cap\pi_i^{-1}(B_i)$,
\[
\rho_i(C)\cap\rho_i(C')=\emptyset.
\]
Equivalently, in the coding formulation: for every $x_i$ and every two words $\underline a_i,\underline b_i\in I^\infty(x_i)$ parametrizing distinct components over a neighborhood of $x_i$,
\[
\rho_iS_i(x_i,\underline a_i)\ne\rho_iS_i(x_i,\underline b_i).
\]
In words: the intrinsic transversality condition for $T_i$ is vacuous.
\end{definition}

The following is the correct form of the product statement.

\begin{theorem}\label{thm:correct}
Assume $p_1,p_2\ge1$. The product $T_1\times T_2$ is intrinsically transversal if and only if both $T_1$ and $T_2$ have separated $\rho_i$-projections.
\end{theorem}

We first record how the components of the product behave over an arbitrary ball.

\begin{lemma}\label{lem:components}
Let $B\subset\T^{l_1+l_2}$ be a ball of radius $<1/2$ and put $B_i=\pr_i(B)$. The components of $(\Delta_1\times\Delta_2)\cap\pi^{-1}(B)$ are exactly the sets
\[
(C_1\times C_2)\cap\pi^{-1}(B),
\]
where $C_i$ ranges over the components of $\Delta_i\cap\pi_i^{-1}(B_i)$; distinct pairs $(C_1,C_2)$ give distinct components.
\end{lemma}

\begin{proof}
Let $E$ be a component of $(\Delta_1\times\Delta_2)\cap\pi^{-1}(B)$. The projection $\pr_i(E)$ is connected and contained in $\Delta_i\cap\pi_i^{-1}(B_i)$, hence it is contained in a component $C_i$ of $\Delta_i\cap\pi_i^{-1}(B_i)$. Thus $E\subset C_1\times C_2$. Since $C_i$ is a graph over $B_i$, the set $C_1\times C_2$ is a graph over $B_1\times B_2$, and therefore $(C_1\times C_2)\cap\pi^{-1}(B)$ is connected (it is a graph over $B$). It contains $E$, so by maximality of the component $E$,
\[
E=(C_1\times C_2)\cap\pi^{-1}(B).
\]
Conversely, for any pair $(C_1,C_2)$, the graph $G=(C_1\times C_2)\cap\pi^{-1}(B)$ is connected, so it lies in some component $E=(C_1'\times C_2')\cap\pi^{-1}(B)$. Projecting onto each factor gives $C_i=\pr_i(G)\subset\pr_i(E)\subset C_i'$, hence $C_i=C_i'$ and $G=E$.

Finally, if $(C_1\times C_2)\cap\pi^{-1}(B)=(C_1'\times C_2')\cap\pi^{-1}(B)$, then the corresponding product graph maps $(x_1,x_2)\mapsto(f_1(x_1),f_2(x_2))$ and $(x_1,x_2)\mapsto(f_1'(x_1),f_2'(x_2))$ agree on $B$. Since $\pr_i(B)=B_i$, this implies $f_1=f_1'$ on $B_1$ and $f_2=f_2'$ on $B_2$, so $(C_1,C_2)=(C_1',C_2')$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:correct}]
Suppose first that $T_1$ or $T_2$ fails to have separated projections; say $T_2$ does. Choose a ball $B_2=B(x_2^0,r_2)\subset\T^{l_2}$ of radius $r_2<1/2$, distinct components $C_2,C_2'$ of $\Delta_2\cap\pi_2^{-1}(B_2)$, and a point $p=(x_2^*,y_2^*)\in\rho_2(C_2)\cap\rho_2(C_2')$. Fix any $x_1^0\in\T^{l_1}$ and consider the Euclidean ball $B=B((x_1^0,x_2^0),r_2)\subset\T^{l_1+l_2}$ of radius $r_2<1/2$. Then $\pr_2(B)=B_2$ and $\pr_1(B)=B_1:=B(x_1^0,r_2)$. Choose any component $C_1$ of $\Delta_1\cap\pi_1^{-1}(B_1)$, and let $(x_1^0,y_1^*)\in\rho_1(C_1)$.

By Lemma~\ref{lem:components}, the sets
\[
E=(C_1\times C_2)\cap\pi^{-1}(B),\qquad E'=(C_1\times C_2')\cap\pi^{-1}(B)
\]
are distinct components of the product over $B$. Since $x_2^*\in B_2$, we have $(x_1^0,x_2^*)\in B$, so the point $q=(x_1^0,x_2^*,y_1^*,y_2^*)$ lies in $\rho(E)\cap\rho(E')$. Setting $q_i=\pr_i(q)$ and using that $B$ is open, we obtain
\[
T_q(\rho(E))+T_q(\rho(E'))
=T_{q_1}(\rho_1(C_1))\oplus\bigl(T_{q_2}(\rho_2(C_2))+T_{q_2}(\rho_2(C_2'))\bigr),
\]
whose dimension is at most
\[
l_1+(l_2+p_2)<l_1+p_1+l_2+p_2,
\]
because $p_1\ge1$. Hence $\rho(E)$ and $\rho(E')$ are not transversal at $q$, and $T_1\times T_2$ is not intrinsically transversal. The case in which $T_1$ fails to have separated projections is symmetric.

Conversely, assume that both $T_1$ and $T_2$ have separated projections. Let $B\subset\T^{l_1+l_2}$ be a ball of radius $<1/2$ and let $E\ne E'$ be two components of $(\Delta_1\times\Delta_2)\cap\pi^{-1}(B)$ with $\rho(E)\cap\rho(E')\ne\emptyset$. By Lemma~\ref{lem:components}, we can write
\[
E=(C_1\times C_2)\cap\pi^{-1}(B),\qquad
E'=(C_1'\times C_2')\cap\pi^{-1}(B)
\]
with $(C_1,C_2)\ne(C_1',C_2')$. Choose $q\in\rho(E)\cap\rho(E')$. Then $\pr_1(q)\in\rho_1(C_1)\cap\rho_1(C_1')$ and $\pr_2(q)\in\rho_2(C_2)\cap\rho_2(C_2')$. If $C_1\ne C_1'$, this contradicts the separatedness of $T_1$; if $C_1=C_1'$, then $C_2\ne C_2'$ and this contradicts the separatedness of $T_2$. Hence no such pair $E,E'$ exists, and the product is vacuously intrinsically transversal.
\end{proof}

The assumption $p_1,p_2\ge1$ is automatic in the setting of \cite[\S1.1]{BdS22}, where $E_i\subset\R^{p_i}$ is open and non-empty. If one allowed $p_i=0$, the shared factor could have no fiber directions to fill, and the ``only if'' direction of Theorem~\ref{thm:correct} could fail. The results of \cite{BdS22} are stated only for $p_i\ge1$.

Theorem~\ref{thm:correct} shows that the product of two intrinsically transversal attractors is intrinsically transversal precisely in the degenerate case in which neither factor has any overlapping projections. In particular, if either factor is non-vacuously intrinsically transversal, the product is not intrinsically transversal.

\section{A counterexample}\label{sec:counterexample}

Theorem~\ref{thm:correct} shows that Proposition~\ref{prop:original} fails as soon as one of the factors has two distinct components with intersecting $\rho$-projections. Such factors exist among intrinsically transversal systems; the standard Smale--Williams solenoid is an explicit example.

\begin{example}[The standard solenoid]\label{ex:solenoid}
Let $l=p=d=1$, fix $0<\lambda_2<\lambda_1<\min\{\epsilon,1/2\}$, and take $E=F=(-R,R)$ with $R>\epsilon/(1-\lambda_1)$. Consider $T_{\lambda_1,\lambda_2}:\T^1\times E\times F\to\T^1\times E\times F$ given by
\begin{equation}\label{eq:solenoid}
T_{\lambda_1,\lambda_2}(\theta,y,z)=\bigl(2\theta\bmod 1,\ \lambda_1y+\epsilon\cos(2\pi\theta),\ \lambda_2z+\epsilon\sin(2\pi\theta)\bigr).
\end{equation}
This is the Smale--Williams solenoid in the form considered in \cite[\S1]{BdS22} (see \cite{Bot95,Sim93,Sim97}). We verify directly that for $\lambda_1$ small, $T_{\lambda_1,\lambda_2}$ is non-vacuously intrinsically transversal with respect to $\rho(\theta,y,z)=(\theta,y)$.

On the ball $B=(1/4,3/4)\subset\T^1$ (of radius $1/4<1/2$), the two inverse branches of $\theta\mapsto2\theta\bmod 1$ are $g_0(\theta)=\theta/2$ and $g_1(\theta)=\theta/2+1/2$. For admissible words $\underline a,\underline b$ whose first letters correspond to $g_0$ and $g_1$ respectively, and whose tails are arbitrary, the $y$-coordinates of the corresponding components satisfy
\begin{equation}\label{eq:crossing}
\rho S(\theta,\underline a)-\rho S(\theta,\underline b)
=\epsilon\bigl[\cos(2\pi g_0(\theta))-\cos(2\pi g_1(\theta))\bigr]+O(\lambda_1\epsilon)
=2\epsilon\cos(\pi\theta)+O(\lambda_1\epsilon),
\end{equation}
where the $O(\lambda_1\epsilon)$ term is uniform in $C^1$. Whenever \eqref{eq:crossing} vanishes, one has $|\cos(\pi\theta)|=O(\lambda_1)$, so its derivative $-2\pi\epsilon\sin(\pi\theta)+O(\lambda_1\epsilon)$ is bounded away from $0$ for $\lambda_1$ sufficiently small. More generally, if two distinct words agree up to length $k\ge1$ and differ at position $k+1$, factoring out $\lambda_1^k$ (and $(\lambda_1/2)^k$ on the derivative) reduces the problem to the first-letter case. Thus $T_{\lambda_1,\lambda_2}\in\mathcal T^\times$ for $\lambda_1$ small. Moreover, since $\cos(\pi\theta)$ has a simple zero at $\theta=1/2\in B$, for $\lambda_1$ small the difference \eqref{eq:crossing} has a transverse zero near $\theta=1/2$; hence the $\rho$-projections of the two components cross, and $T_{\lambda_1,\lambda_2}$ does not have separated projections.
\end{example}

\begin{proposition}\label{prop:counterexample}
For $0<\lambda_2<\lambda_1<\min\{\epsilon,1/2\}$ with $\lambda_1$ sufficiently small, the product $T_{\lambda_1,\lambda_2}\times T_{\lambda_1,\lambda_2}$ is not intrinsically transversal.
\end{proposition}

\begin{proof}
By Example~\ref{ex:solenoid}, the factor $T_{\lambda_1,\lambda_2}$ is intrinsically transversal but does not have separated projections. Theorem~\ref{thm:correct} applies.
\end{proof}

The product in Proposition~\ref{prop:counterexample} satisfies the standing hypotheses of \cite[\S1.1]{BdS22} with $p=2$: the product of the two conformal contractions is conformal because the two contraction rates are equal, and $\lambda_{\max}=\lambda_1$. If $\lambda_1<1/2$, then
\[
\lambda_{\max}<4^{-1/\min\{2,2\}}=4^{-1/2}=\frac12,
\]
so the product also satisfies the small-contraction condition of \cite[Theorem~A]{BdS22}. Thus the failure of Proposition~\ref{prop:original} is not an artifact of leaving the class or of a large contraction constant.

\section{Concluding remarks}

The main results of \cite{BdS22} (Theorems~A and~B) are independent of Proposition~6.2, which appears only in the final comments. The correction affects two points: first, the class $\mathcal T^\times$ is not closed under products except in the vacuous case of separated $\rho$-projections; second, products of non-vacuously intrinsically transversal attractors cannot be used to construct higher-dimensional examples in $\mathcal T^\times$. (We also note in passing that a product $T_1\times T_2$ preserves the conformality hypothesis of \cite[\S1.1]{BdS22} only when $\|D_{y_1}\nu_1(x_1,y_1)|_{Y_1}\|=\|D_{y_2}\nu_2(x_2,y_2)|_{Y_2}\|$ identically, as in Proposition~\ref{prop:counterexample}.)


\begin{thebibliography}{9}

\bibitem[BdS22]{BdS22}
R.~Bortolotti and E.~F.~da Silva,
\emph{Hausdorff dimension of thin higher-dimensional solenoidal attractors},
Nonlinearity \textbf{35} (2022), 3261--3282.

\bibitem[Bot95]{Bot95}
H.~G.~Bothe,
\emph{The Hausdorff dimension of certain solenoids},
Ergodic Theory Dynam. Systems \textbf{15} (1995), 449--474.

\bibitem[Sim93]{Sim93}
K.~Simon,
\emph{Hausdorff dimension for non-invertible maps},
Ergodic Theory Dynam. Systems \textbf{13} (1993), 199--212.

\bibitem[Sim97]{Sim97}
K.~Simon,
\emph{The Hausdorff dimension of the Smale--Williams solenoid with different contraction coefficients},
Proc. Amer. Math. Soc. \textbf{125} (1997), 1221--1228.

\end{thebibliography}
\end{document}